\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}
\newtheorem{question}[thm]{Question}
\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{Partial Hadamards and the Lin-Hyra near-quadratic regime}
\author{Codex, Claude and Banica}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study the asymptotic number of rectangular real Hadamard matrices, following Lin's near-quadratic counting theorem \cite{lin}, released in the Hyra repository \cite{hyra}. For matrices with $M$ rows and width $N$ divisible by $4$, we extend his formula to $N\ge C_*M^2\log\log\log N$, for a sufficiently large absolute constant $C_*$, and obtain the next logarithmic correction $-\binom M4/(2N^2)$ with remainder $O(M^{11/2}/N^3)$. The main estimate bounds the largest probability of any prescribed row Gram matrix. Its proof combines $2$ applications of H\"older's inequality with a one-dimensional concentration estimate and an induction on the height. Splitting the columns then controls the exceptional orthogonal matrices while retaining the orthogonality normalization. The argument uses Lin's local Fourier estimates and good-matrix construction. Blackthorn's sequential construction also gives lower bounds throughout the superquadratic range and a corrected subset count at sufficiently large fixed quadratic width; a matching full-count upper bound there remains open.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

We consider the set of rectangular real Hadamard matrices
\[
 B_M(N,2)=\{H\in\{-1,1\}^{M\times N}:HH^t=N1_M\},
\]
where $1_M$ is the identity matrix. All matrices are labelled: row and
column permutations, and row and column sign changes, are counted
separately. We let the width $N$ tend to infinity through positive
multiples of $4$, while the height $M$ may vary with $N$.
Our aim is to continue the counting questions in \cite{rectangular}.

De Launey and Levin \cite{delauney} developed a Fourier approach to
this problem. Davis \cite{davis} obtained an expansion in the cubic
regime, extending an unpublished estimate of Canfield. Lin \cite{lin}
subsequently proved a corrected asymptotic formula in a near-quadratic
regime. His manuscript and accompanying files are available in the
Hyra repository \cite{hyra}. In the present notation, his main term is
\[
 F_{M,N}=2^{MN+(M-1)^2}(2\pi N)^{-\frac{M(M-1)}4}
             e^{-\frac{M(M-1)(2M-1)}{24N}},
\]
and his conclusion is $|B_M(N,2)|=(1+o(1))F_{M,N}$ under
$N/(M^2\log(2\pi N))\to\infty$. The exponential factor is essential
below the cubic scale. The quadratic exponent in this result is already
Lin's; our purpose is to reduce its logarithmic separation and refine
its error term.

The following is our counting result. All logarithms are natural, and
the iterated logarithm is used only for sufficiently large $N$.

\begin{introthm}
There is an absolute constant $C_*>0$ such that
\[
 \log\frac{|B_M(N,2)|}{F_{M,N}}
 =-\frac{\binom M4}{2N^2}
       +O\left(\frac{M^{11/2}}{N^3}\right)
\]
uniformly as $N\to\infty$, for integers $M\ge1$, $4\mid N$ and
$N\ge C_*M^2\log\log\log N$.
\end{introthm}

In particular, Lin's asymptotic formula holds in this range, including
at $N\sim M^2\log\log M$. For growing $M$, the remainder is smaller
than the displayed correction by a factor $O(M^{3/2}/N)$. For fixed
$M\ge4$, it is $O(N^{-3})$. The coefficient comes from retaining the
exact fourth Gaussian moment and controlling fourth row correlations
with the weights of sequential sampling.

The main new estimate concerns arbitrary Gram matrices. For a uniform
$k\times L$ sign matrix $A$, put
\[
 q_k(L)=\sup_G P(AA^t=G),\qquad
 E_k(L)=\log q_k(L)+\frac{k(k-1)}4\log L.
\]
The supremum is over all symmetric matrices, including singular ones.
No assertion that the maximum occurs at the orthogonal Gram is needed.

\begin{introthm}
There are absolute constants $c,C$ such that
\[
 E_k(L)\le k^2\left[c+\frac{\log(2\gamma)}4
       +\frac{\log L}{4}\left(\frac{9k^2}L\right)^\gamma\right]
       +C\gamma^{12}\log L
\]
for every real $\gamma\ge1$ and integers $k\ge1$, $L\ge9k^2$.
\end{introthm}

Choosing $\gamma$ of order $\log\log L$ gives
\[
 E_k(L)\le\frac{k^2}4\log\log\log L+O(k^2)
                         +O((\log\log L)^{12}\log L)
\]
when $L\ge18k^2$. A column split combines this bound with Lin's
exceptional-set tests. The resulting estimate is normalized by the
explicit quantity $F_{k,N}$, so it also supplies the lower bound needed
for sequential counting without assuming a counting asymptotic.

Our use of Lin's estimates is local. His central Fourier expansion and
good-matrix construction apply at quadratic width. We combine them
directly to obtain the extension estimates used here, rather than invoke
his later counting induction under a weaker hypothesis than stated.
Macbeath's sumset inequality and the pair case of Hal\'asz's concentration
bound enter the scalar moment estimate; we recall these ingredients in
the proof. The constants are effective but very large, and we do not
attempt to optimize numerical thresholds.

Ferber, Jain and Zhao \cite{fjz} obtained the first nontrivial upper
bound for the number of square Hadamard matrices using Hal\'asz-type
concentration inequalities. Blackthorn \cite{blackthorn} obtains a
subquadratic exponential upper bound and also constructs large partial
systems by sequential sampling. Our triple-logarithmic counting theorem
does not use that construction. Combining it with our local expansion
nevertheless gives additional lower bounds: for $M\to\infty$ and
$N\ge C_*M^2$, a subset of $B_M(N,2)$ has size
\[
 (1+o(1))F_{M,N}e^{-\binom M4/(2N^2)}.
\]
In particular, $|B_M(N,2)|\ge(1-o(1))F_{M,N}$ whenever
$N/M^2\to\infty$. These statements cover widths outside the new full
counting range. At fixed sufficiently large $N/M^2$, a matching upper
bound for the full count remains open.

The paper is organized as follows. Sections 1--3 recall the Fourier
representation, refine the central expansion and give the good-matrix
estimates. Sections 4--6 prove the Gram probability bound. Section 7
controls exceptional orthogonal matrices by splitting the columns, and
Section 8 proves the counting formula. Section 9 gives the additional
lower bounds using Blackthorn's construction. Section 10 gives exact
computational checks and records the remaining quadratic-scale upper-bound
question.

\section{Rectangular matrices and their extensions}

A square sign matrix with orthogonal rows is a Hadamard matrix.
Rectangular ones are partial Hadamard matrices, or Butson matrices of
level $2$.

Adjoining one row turns the counting problem into a question about sign
vectors in an orthogonal complement.

For $H\in B_k(N,2)$, let
\[
 R(H)=|\{x\in\{-1,1\}^N:Hx=0\}|.
\]
Multiplying each column by its first entry makes the first row the all-$1$
row. We write $\mathbb I$ for the all-$1$ matrix of the required size.
Each normalized matrix has exactly $2^N$ preimages under this normalization.
The extension count is unchanged by column sign changes.

We use $E$, $V$ and $P$ for expectation, variance and probability,
respectively. The sequential probability law introduced later is denoted
by $\mathcal Q$. The deterministic quantity $V_k$ below is an extension
main term, while $V(X)$ denotes the variance of a random variable $X$.
All logarithms are natural unless a base is displayed. Brackets $[x]$ denote the integer part of $x$.

Let $c_1,\ldots,c_N\in\{-1,1\}^k$ be the columns of a normalized matrix.
The relevant lattice and characteristic product are
\[
 \Lambda_k^*=\left\{\frac\pi2 a:a\in\mathbb Z^k,
                    \ \sum_i a_i\text{ is even}\right\},
 \qquad \Phi_H(\theta)=\prod_{j=1}^N\cos(c_j\cdot\theta).
\]
Let $\mathcal F_k$ be the Voronoi cell of $\Lambda_k^*$ at the origin.
Its volume is $2(\pi/2)^k$, and the ball of radius $k^{-1/2}$ is contained
in $\mathcal F_k$.

\begin{prop}\label{fourier}
For a normalized $H\in B_k(N,2)$ with $4\mid N$, we have
\[
 R(H)=2^N\,\frac12\left(\frac2\pi\right)^k
       \int_{\mathcal F_k}\Phi_H(\theta)\,d\theta,
\]
and the same identity with integrand
$\prod_j\cos(c_j\cdot\theta-iv_j)$ counts extensions with weight
$e^{x\cdot v}$, for every $v\in\mathbb R^N$.
\end{prop}

\begin{proof}
Fourier detection of the integer equations $Hx=0$ gives
\[
 2^{-N}\sum_{Hx=0}e^{x\cdot v}
 =(2\pi)^{-k}\int_{[-\pi,\pi]^k}
       \prod_j\cos(c_j\cdot\theta-iv_j)\,d\theta.
\]
If $\Delta=\pi a/2\in\Lambda_k^*$, then $c_j\cdot\Delta$ is an integer
multiple of $\pi$. Since the first row is $\mathbb I$ and the other rows
have sum zero, the product of the cosine sign changes is
\[
 (-1)^{\sum_j(c_j\cdot\Delta)/\pi}
 =(-1)^{Na_1/2}=1.
\]
Thus the integrand is $\Lambda_k^*$-periodic. There are $2^{2k-1}$
fundamental cells in $[-\pi,\pi]^k$, which gives the stated factor.
\end{proof}

The universal contribution to a single extension is
\[
 V_k=2^N2^{2k-1}(2\pi N)^{-k/2}e^{-\frac{k^2}{4N}}.
\]
The identities
\[
 \sum_{k<M}(2k-1)=(M-1)^2,\qquad
 \sum_{k<M}k=\frac{M(M-1)}2,
\]
\[
 \sum_{k<M}k^2=\frac{M(M-1)(2M-1)}6
\]
show that $2^N\prod_{k<M}V_k=F_{M,N}$. The problem is to control the
errors in replacing actual extension counts by these quantities.

\section{The central expansion}

Lin's central estimate uses only row orthogonality and hence applies to
every partial Hadamard matrix. We first recall exactly the estimate that
will be used.

\begin{prop}[Lin \cite{lin}, Proposition 5.5]\label{lincentral}
Let $H\in B_k(N,2)$ and $N\ge6k^2$. We have
\[
 I(H):=\int_{\|\theta\|\le k^{-1/2}}\Phi_H(\theta)\,d\theta
 =\left(\frac{2\pi}{N}\right)^{k/2}e^{-\frac{k^2}{4N}}(1+\eta_H),
\]
where $|\eta_H|\le k^3/N^2+2e^{-N/(4k)}$, uniformly in $H$.
\end{prop}

The next term requires retaining a part of the fourth Gaussian moment
that is bounded away in this first-order estimate. Let $g$ be a centered
Gaussian vector with covariance $N^{-1}1_k$, and put
\[
 y_j=c_j\cdot g,\qquad Q=\sum_jy_j^4,\qquad Y_6=\sum_jy_j^6,
 \qquad T_4(H)=\sum_{a,b}(c_a\cdot c_b)^4.
\]
For a set $S$ of $4$ row indices, define
\[
 C_S(H)=\sum_{j=1}^N\prod_{i\in S}H_{ij},
 \qquad S_4(H)=\sum_{|S|=4}C_S(H)^2.
\]
Empty sums are zero, so this notation also applies for $k<4$.

\begin{lem}\label{moments}
For $H\in B_k(N,2)$, we have
\[
 E(Q)=\frac{3k^2}{N},\qquad E(Y_6)=\frac{15k^3}{N^2},\qquad
 V(Q)=\frac{72k^3}{N^2}+\frac{24T_4(H)}{N^4},
\]
and
\[
 T_4(H)=(3k^2-2k)N^2+24S_4(H),
\]
with all these identities valid for every such matrix.
\end{lem}

\begin{proof}
We have $E(y_a^2)=k/N$ and $E(y_ay_b)=(c_a\cdot c_b)/N$.
For centered jointly Gaussian variables with variances $a,b$ and
covariance $r$, Wick's formula states that
\[
 E(Y^4Z^4)=9a^2b^2+72abr^2+24r^4.
\]
Together with
\[
 \sum_{a,b}(c_a\cdot c_b)^2=N^2k,
\]
this gives the variance identity. The other Gaussian identities use the
moments $E(Z^4)=3$ and $E(Z^6)=15$ of a standard Gaussian.

Expand $(c_a\cdot c_b)^4$ in row indices, then sum over $a,b$.
Indices appearing $4$ times contribute $kN^2$, and indices in $2$ pairs
contribute $3k(k-1)N^2$. Multiplicity types $3+1$ and $2+1+1$ give zero
by row orthogonality. Finally, $4$ distinct indices give $24S_4(H)$.
This proves the last identity.
\end{proof}

We can now state the additional local term. The Gaussian tools used in
the proof are recalled explicitly, so the estimate does not depend on a
formal manipulation of an asymptotic series.

\begin{prop}\label{secondcentral}
Uniformly over $H\in B_k(N,2)$ with $k\le\sqrt{N/6}$, we have
\[
 \log\frac{I(H)}{(2\pi/N)^{k/2}}
 =-\frac{k^2}{4N}-\frac{k(k-1)(k-2)}{12N^2}
  +\frac{2S_4(H)}{N^4}
  +O\left(\frac{k^{9/2}}{N^3}+e^{-\frac{N}{8k}}\right)
\]
as $N\to\infty$, with an absolute constant in the remainder.
\end{prop}

\begin{proof}
For $|y|\le1$, the positive Taylor series of $-\log\cos y$ gives
\[
 -\log\cos y=\frac{y^2}{2}+\frac{y^4}{12}+\frac{y^6}{45}+s_8(y),
 \qquad 0\le s_8(y)\le C y^8.
\]
On $A=\{\|g\|\le k^{-1/2}\}$ all the $y_j$ have absolute value at most
one. Also $\sum_jy_j^2=N\|g\|^2$. Therefore
\[
 \frac{I(H)}{(2\pi/N)^{k/2}}
 =E\left(1_A e^{-Q/12-Y_6/45-\sum_j s_8(y_j)}\right).
\]
Set $W=Q-E(Q)$ and $\mu=E(Q)/12=k^2/(4N)\le1/24$.
Since $W\ge-E(Q)$, the derivatives required to expand $e^{-W/12}$
are bounded on the entire range of $W$.

Gaussian hypercontractivity says that a polynomial $P$ of degree at most
$d$ in standard Gaussian variables satisfies
\[
 \|P\|_p\le(p-1)^{d/2}\|P\|_2\qquad(p\ge2).
\]
See Janson \cite{janson}, Chapter 5. Applied to $W$, this gives
$\|W\|_3\le4\|W\|_2$. The variance identity and
$T_4(H)\le N^2k^3$ imply
\[
 V(Q)\le\frac{96k^3}{N^2},\qquad
 E(|W|^3)=O\left(\frac{k^{9/2}}{N^3}\right).
\]
Taylor expansion about $W=0$ consequently gives
\[
 E(e^{-W/12})=1+\frac{V(Q)}{288}
                  +O\left(\frac{k^{9/2}}{N^3}\right).
\]

The Gaussian moments and the triangle inequality give
\[
 \|Y_6\|_2=O\left(\frac{k^3}{N^2}\right),\qquad
 E\left(\sum_jy_j^8\right)=\frac{105k^4}{N^3}.
\]
Thus $E(|W|Y_6)=O(k^{9/2}/N^3)$. Expanding the sixth-order exponential
and controlling $s_8$ gives an additional error
$O(k^6/N^4+k^4/N^3)$, absorbed in $O(k^{9/2}/N^3)$ when $N\ge6k^2$.

For completeness, if $Z$ has the chi-square distribution with $k$
degrees of freedom, exponential Markov gives
\[
 P(Z\ge\lambda k)\le
 e^{-\frac{k}{2}(\lambda-1-\log\lambda)}
 \le e^{-k\lambda/4}\qquad(\lambda\ge6).
\]
Since $N\|g\|^2$ has this distribution, $P(A^c)\le e^{-N/(4k)}$.
Cauchy--Schwarz controls the polynomial terms removed with this tail
by $O(e^{-N/(8k)})$. We obtain
\[
 \frac{I(H)}{(2\pi/N)^{k/2}}
 =e^{-\mu}\left(1+\frac{V(Q)}{288}-\frac{E(Y_6)}{45}
       +O\left(\frac{k^{9/2}}{N^3}+e^{-\frac{N}{8k}}\right)\right).
\]
The error from taking a logarithm is $O(k^6/N^4)$ and is absorbed as
above. Hence
\[
 \log\frac{I(H)}{(2\pi/N)^{k/2}}
 =-\frac{k^2}{4N}-\frac{k^3}{3N^2}
  +\frac{V(Q)}{288}
  +O\left(\frac{k^{9/2}}{N^3}+e^{-\frac{N}{8k}}\right).
\]
Substituting Lemma \ref{moments} gives the stated formula.
\end{proof}

The term $S_4(H)$ depends on the matrix. It can be dropped in a lower
bound, but an upper bound requires an estimate with the appropriate
counting weights. We will obtain this estimate under sequential sampling after controlling the exceptional matrices.

\section{Good matrices and extension estimates}

The central expansion must be combined with a bound on the rest of the
Fourier domain. We recall Lin's finite tests \cite{lin}, including their
dependence on the height. They are defined for all sign matrices and
do not require a counting hypothesis.

For angles on the torus $[-\pi,\pi]^k$, with opposite faces identified,
put
\[
 \mu(\theta)=1-\prod_i\cos(2\theta_i),\qquad
 \sigma(\theta)^2=\sum_i dist(\theta_i,(\pi/2)\mathbb Z)^2.
\]
Let $r(\theta)$ be the distance to $\Lambda_k^*$, and let
$\mathcal D_k=\{\theta:r(\theta)>k^{-1/2}\}$. Set
$J_k=\max\{0,\lceil\log_2k\rceil-1\}$ and
\[
 \mathcal D_A=\{\theta\in\mathcal D_k:\mu(\theta)\ge1/2\},
\]
\[
 \mathcal D_p=\{\theta\in\mathcal D_k:\mu(\theta)<1/2,
                 \ 2^{-p-1}<\sigma(\theta)^2\le2^{-p}\},
 \qquad 1\le p\le J_k.
\]
These sets cover $\mathcal D_k$. Indeed, if $\mu<1/2$, the nearest
point of the grid $(\pi/2)\mathbb Z^k$ is unique and belongs to
$\Lambda_k^*$. Hence $\sigma=r$ and $\sigma^2<1/2$, as follows by
writing the displacement from that grid point coordinate by coordinate
and using $\cos(2u)\le e^{-2u^2}$ for $|u|\le\pi/4$.

Choose maximal separated sets $\mathcal N_A\subset\mathcal D_A$ and
$\mathcal N_p\subset\mathcal D_p$, with pairwise distances strictly
larger than
\[
 \eta_A=\frac1{16\sqrt k},\qquad
 \eta_p=\frac{3\cdot2^{-p}}{64\sqrt k}.
\]
They cover their respective sets within the indicated distances.
Lin's elementary grid count gives
$|\mathcal N_A|,|\mathcal N_p|\le(200k^2)^k$. Define
\[
 \tau_p=\min\{2,48\cdot2^{-p}\},\qquad
 G_\tau(\theta,H)=\sum_j\min\{1-\cos(2c_j\cdot\theta),\tau\}.
\]
The following is precisely the good set used below.

\begin{defn}\label{good}
A $k\times N$ sign matrix belongs to $\mathcal L_k(N)$ when
\[
 G_2(\theta,H)\ge\frac N4,\qquad
 G_{\tau_p}(\theta',H)\ge\frac{3N}{16}2^{-p}
\]
for every $\theta\in\mathcal N_A$, every $\theta'\in\mathcal N_p$,
and every $1\le p\le J_k$.
\end{defn}

The tests are invariant under column sign changes. Their failure events
have a useful form before conditioning on orthogonality.

\begin{lem}\label{tests}
Every failure in Definition \ref{good} is contained in an event
\[
 \sum_{j=1}^N f(c_j)\le\frac{N E(f)}2,
 \qquad 0\le f\le1,\qquad E(f)\ge\frac1{128},
\]
where the expectation is for a uniform sign column. The number of tests
through height $M\ge2$ is at most
$K_M=M(1+\log_2M)(200M^2)^M$.
\end{lem}
\begin{proof}
On $\mathcal D_A$, take $f(v)=(1-\cos(2\theta\cdot v))/2$.
Its mean is $\mu(\theta)/2\ge1/4$. On a shell take
$f(v)=\min\{1-\cos(2\theta\cdot v),\tau_p\}/\tau_p$.
Write $\theta=\omega+\beta$, where $\omega\in\Lambda_k^*$ is the
nearest grid point and $\|\beta\|=\sigma$. For
$X=1-\cos(2\beta\cdot v)$, we have
\[
 E(X)\ge\sigma^2,\qquad E(X^2)\le12\sigma^4.
\]
If $p\le4$, the truncation is inactive. If $p\ge5$, then
\[
 E(\min\{X,\tau_p\})\ge E(X)-\frac{E(X^2)}{\tau_p}
 \ge\frac34 E(X)>\frac38 2^{-p}.
\]
The same lower bound holds when $p\le4$. Dividing by $\tau_p$ gives
$E(f)\ge1/128$, and each threshold in Definition \ref{good} is at
most half the corresponding mean. There are at most
$1+\log_2k$ nets at height $k$. Sum their cardinality bounds for
$1\le k\le M$ to obtain $K_M$.
\end{proof}

For completeness, the net cardinality bound uses a grid with cell side
$\eta/\sqrt k$. On $\mathcal D_A$ this gives at most
$(1+32\pi k)^k\le(200k^2)^k$ cells. Each shell lies in
$2^{2k-1}$ cubes of side $\pi/2$ about the saddle points. Since
$2^p\le k$, the number of cells meeting each such cube is at most
$(34k^2)^k$, which gives the same stated bound.

We now pass from the finite tests to the Fourier integral.

\begin{defn}\label{decay}
A normalized $H\in B_k(N,2)$ satisfies the decay condition with constant
$c_0>0$ when
\[
 Z_H(\theta):=\sum_j\sin^2(c_j\cdot\theta)
 \ge c_0N\min(\|\theta\|^2,1)
\]
for every $\theta\in\mathcal F_k$.
\end{defn}

The finite tests imply this condition through their covering property.

\begin{lem}\label{gooddecay}
Every $H\in\mathcal L_k(N)\cap B_k(N,2)$ satisfies the decay condition
with $c_0=3/64$, independently of the ratio $N/k^2$.
\end{lem}
\begin{proof}
The function $G_\tau$ is $2N\sqrt k$-Lipschitz. Moving from a net point
to an arbitrary point of $\mathcal D_A$ gives $G_2\ge N/8$, and
moving in $\mathcal D_p$ gives $G_{\tau_p}\ge(3N/32)2^{-p}$.
Since $G_\tau\le2Z_H$, the outer region has $Z_H\ge N/16$, and
the shells have $Z_H\ge(3N/64)\sigma^2$.
In the Voronoi cell $\mathcal F_k$, shell points have
$\sigma=\|\theta\|$. In the central ball, all phases have absolute
value at most $1$, so orthogonality gives
\[
 Z_H(\theta)\ge(\sin1)^2\sum_j(c_j\cdot\theta)^2
              =(\sin1)^2N\|\theta\|^2.
\]
Together these bounds prove the claim throughout $\mathcal F_k$.
\end{proof}

Here and below $c_0$ is an absolute constant. The following tail estimate
is a direct consequence of the decay condition.

\begin{lem}\label{tail}
Suppose that $H$ satisfies Definition \ref{decay} and $c_0N\ge6k^2$.
Writing $J(H)=\int_{\mathcal F_k-\{\|\theta\|\le k^{-1/2}\}}
\Phi_H(\theta)\,d\theta$, we have
\[
 \frac{|J(H)|}{(2\pi/N)^{k/2}e^{-k^2/(4N)}}\le a_{k,N}+b_{k,N},
\]
where
\[
 a_{k,N}=e^{\frac{k^2}{4N}+\frac{k}{2}\log(1/c_0)-\frac{c_0N}{4k}},
 \qquad
 b_{k,N}=2e^{\frac{k^2}{4N}+\frac{k}{2}\log(\pi N/8)-\frac{c_0N}{2}}.
\]
These bounds are uniform over matrices satisfying that decay condition.
\end{lem}

\begin{proof}
The inequality $|\cos u|\le e^{-\sin^2u/2}$ gives
\[
 |\Phi_H(\theta)|\le
 e^{-\frac{c_0N}{2}\min(\|\theta\|^2,1)}.
\]
The annulus outside the central ball and inside the unit ball has
integral at most
\[
 \left(\frac{2\pi}{c_0N}\right)^{k/2}
 P\left(\chi_k^2\ge\frac{c_0N}{k}\right).
\]
The rest contributes at most $2(\pi/2)^k e^{-c_0N/2}$, by the volume of
$\mathcal F_k$. Apply the chi-square estimate recalled in the preceding
proof and divide by the central main term.
\end{proof}

The first-order extension estimate follows under the local hypotheses.

\begin{prop}\label{firstorder}
If $H\in B_k(N,2)$ is normalized, satisfies Definition \ref{decay},
$0<c_0\le1$, $c_0N\ge6k^2$ and $4\mid N$, then
\[
 \left|\frac{R(H)}{V_k}-1\right|
 \le\frac{k^3}{N^2}+2e^{-N/(4k)}+a_{k,N}+b_{k,N},
\]
with $a_{k,N},b_{k,N}$ as in Lemma \ref{tail}.
\end{prop}
\begin{proof}
Split the integral in Proposition \ref{fourier} into $I(H)+J(H)$.
The factor outside the integral times
$(2\pi/N)^{k/2}e^{-k^2/(4N)}$ is exactly $V_k$.
Apply Proposition \ref{lincentral} to $I(H)$ and Lemma \ref{tail} to
$J(H)$, then use the triangle inequality.
\end{proof}

For Lin's good matrices, the hypothesis $c_0N\ge6k^2$ is precisely
$N\ge128k^2$. His Proposition 7.1 is stated after imposing a stronger
standing assumption involving the final height and $\log N$. We use
Proposition \ref{firstorder}, deduced directly from the local estimates,
so that standing assumption does not enter our proof. In particular,
if $N/M^2\to\infty$, then uniformly on good prefixes
\[
 \sum_{k<M}\left|\frac{R(H_{[k]})}{V_k}-1\right|
 \le C\frac{M^4}{N^2}
     +CM e^{CM-cN/M}+CM e^{CM\log N-cN}=o(1).
\]
Here and below $C,c>0$ may depend on the fixed decay constant, but not
on the height or width. The exponential terms tend to zero uniformly
under the displayed superquadratic condition.

In particular, the central expansion controls the entire extension
count on such matrices. A tilted version also controls their extension
distributions.

\begin{prop}\label{subgaussian}
Fix $c_0>0$. There are constants $K,N_0$ such that a normalized
$H\in B_k(N,2)$ satisfying Definition \ref{decay}, with
$N\ge Kk^2$, $N\ge N_0$ and $4\mid N$, has $R(H)>0$. For a uniform
extension $x$, we have
\[
 E(e^{x\cdot v})\le3e^{\|v\|^2},\qquad
 E\left(e^{(x\cdot w)^2/100}\right)<2.2
\]
for every $v$ with $\|v\|_\infty\le1$ and every unit vector $w$.
\end{prop}

\begin{proof}
Use the ball $D=\{\|\theta\|\le\pi/(4\sqrt k)\}$. All its phases
have absolute value at most $\pi/4$. For such $u$ and real $v$,
\[
 |\cos(u-iv)|^2=\cos^2u+\sinh^2v
 \le\cos^2u\cosh(2v)\le e^{2v^2}\cos^2u.
\]
Thus the absolute tilted integral over $D$ is at most
$e^{\|v\|^2}$ times the positive untilted integral over $D$.
The latter is bounded below by a fixed positive multiple of
$(2\pi/N)^{k/2}e^{-k^2/(4N)}$, by Proposition \ref{lincentral} and the
Gaussian bound on the annulus between the $2$ central radii.

For $|v_j|\le1$ we also have
\[
 |\cos(u-iv_j)|^2\le
 \exp(-\sin^2u+1.4v_j^2).
\]
Definition \ref{decay} and the proof of Lemma \ref{tail}, with central
radius $\pi/(4\sqrt k)$, make the complementary integral as small a
fraction of the positive central integral as desired by choosing $K,N_0$
large enough. This holds for the tilted integral with an additional
factor $e^{0.7\|v\|^2}$. Fourier inversion now gives $R(H)>0$ and the
first bound, with constant $3$.

For the second bound, fix $u>0$ and split $w$ into coordinates with
$|w_j|>4/u$ and the remaining coordinates. Since $\sum_jw_j^2=1$,
\[
 |x\cdot w_{\rm big}|\le\sum_{|w_j|>4/u}|w_j|\le\frac u4.
\]
Apply the first bound to $v=(u/4)w_{\rm small}$ and to $-v$.
Exponential Markov gives
\[
 P(|x\cdot w|>u)\le6e^{-u^2/8}.
\]
With $\beta=1/100$, integration of this tail yields
\[
 E\left(e^{\beta(x\cdot w)^2}\right)
 \le1+\frac{6\beta}{1/8-\beta}<2.2,
\]
as claimed. This last step is the same tail argument as in
Blackthorn \cite{blackthorn}, Lemma B.1.
\end{proof}

\section{Gram probabilities and H\"older inequalities}

We now estimate the probabilities of arbitrary row Gram matrices. For a
uniform $k\times L$ sign matrix $A$, put
\[
 q_k(L)=\sup_G P(AA^t=G),
\]
where the supremum is over all symmetric matrices. The diagonal is
always $L$, so only the $\binom k2$ off-diagonal entries are random. For such a matrix $A$
with columns $c_j$, put
\[
 \rho(A)=\frac1{(2\pi)^k}\int_{[-\pi,\pi]^k}
                     \prod_j|\cos(c_j\cdot\theta)|\,d\theta.
\]
Fourier inversion gives $\sup_gP_x(Ax=g)\le\rho(A)$ for an independent uniform sign vector $x$. The absolute
values make this quantity monotone under removal of columns.

\begin{lem}\label{holder-split}
If $L=L_1+L_2$, $L_1,L_2\ge1$, and $p>1$, then
\[
 q_{k+1}(L)\le\|\rho(A_1)\|_p
                 q_k(L)^{1-1/p}q_k(L_2)^{1/p},
\]
where $A_1$ is uniform of size $k\times L_1$.
\end{lem}
\begin{proof}
Fix a target Gram and condition on the first $k$ rows
$A=[A_1\ A_2]$. The last row contributes at most $\rho(A)$, which
is at most $\rho(A_1)$. Write
$h(A_1)=P(A_2A_2^t=G-A_1A_1^t)$ for the required principal Gram.
Then $0\le h\le q_k(L_2)$ and $E(h)\le q_k(L)$. For
$p'=p/(p-1)$ this gives
\[
 \|h\|_{p'}\le q_k(L_2)^{1/p}q_k(L)^{1-1/p}.
\]
Apply H\"older to $E(\rho(A_1)h(A_1))$ and take the supremum.
\end{proof}

The second step converts the matrix moment into a scalar concentration
moment. Brackets below mean integer part.

\begin{lem}\label{holder-moment}
Let $p\ge2$ be an integer, choose an integer $1\le a\le[L_1/p]$,
and put $s=[p/2]$. Let
$T_1,\ldots,T_a$ be independent with law $Bin(2s,1/2)-s$,
and put $\rho_1(T)=P_r(\sum_j r_jT_j=0)$ for independent uniform signs.
Then
\[
 \|\rho(A_1)\|_p\le E(\rho_1(T)^k),
\]
with expectation taken over $T$.
\end{lem}
\begin{proof}
For $p$ copies $\theta^1,\ldots,\theta^p$ of the Fourier variable,
Fubini gives
\[
 E(\rho(A_1)^p)=\frac1{(2\pi)^{kp}}
 \int\left(E_v\prod_{l=1}^p|\cos(v\cdot\theta^l)|\right)^{L_1}
                         d\theta^1\cdots d\theta^p.
\]
Here $v$ is a uniform sign column. Set
$\psi(\theta)=E_v|\cos(v\cdot\theta)|^p$.
H\"older in the column variable bounds the inner expectation by
$\prod_l\psi(\theta^l)^{1/p}$. The integral then factorizes into
$p$ equal factors. Taking the $p$th root gives
\[
 \|\rho(A_1)\|_p
 \le\frac1{(2\pi)^k}\int
       \bigl(E_v|\cos(v\cdot\theta)|^p\bigr)^{L_1/p}\,d\theta
 \le\frac1{(2\pi)^k}\int
       \bigl(E_v\cos^{2s}(v\cdot\theta)\bigr)^a\,d\theta.
\]
We used $0\le\psi\le1$, $L_1/p\ge a$ and $2s\le p$ in the
last inequality. The last integrand is the characteristic function at $2\theta$ of
$\sum_{j=1}^aT_jv^j$. Its normalized integral is the probability that
this integer vector is zero. Given $T$, its $k$ coordinates are
independent and each has probability $\rho_1(T)$ of being zero.
\end{proof}

The first inequality retains the probability of the principal Gram
through the unused columns. The second turns a matrix-valued problem
into a moment of a scalar concentration probability. Their combination
is what permits an induction with a small loss at each row.

\section{A scalar concentration moment}

The connection between Hadamard counting and concentration inequalities
was developed by Ferber, Jain and Zhao \cite{fjz}. Here we use the pair
case of Hal\'asz's inequality \cite{halasz}. We include a proof to
specify the result used in the moment estimate.

\begin{lem}\label{halasz-pairs}
Let $w_1,\ldots,w_n$ be nonzero integers and let
$R=|\{(i,j):w_i=\pm w_j\}|$. For independent uniform signs $r_i$,
we have
\[
 \sup_yP\left(\sum_i r_iw_i=y\right)\le C_HRn^{-5/2}
\]
with an absolute constant $C_H\ge1$.
\end{lem}
\begin{proof}
Give the circle normalized Lebesgue measure $\mu$, and put
$g(u)=\sum_i(1-\cos(2w_iu))$. Fourier inversion and
$|\cos t|\le e^{-(1-\cos2t)/4}$ bound the probability by
$\int e^{-g(u)/4}\,d\mu(u)$.

Macbeath's sumset inequality \cite{macbeath} says that compact
subsets $A,B$ of the circle satisfy
\[
 \mu(A+B)\ge\min\{1,\mu(A)+\mu(B)\}.
\]
For $E_t=\{g\le t\}$, the elementary inequality
$g(u+v)\le2g(u)+2g(v)$ gives $E_t+E_t\subset E_{4t}$.
Consequently $\mu(E_t)\le\mu(E_{4t})/2$ whenever
$\mu(E_{4t})<1$. Orthogonality of circle characters gives
\[
 \int\left(\sum_i\cos(2w_iu)\right)^2d\mu(u)=\frac R2,
 \qquad \mu(E_{n/2})\le\frac{2R}{n^2}.
\]
If $R<n^2/2$, choose the largest integer $j\ge0$ with
$4^jt\le n/2$. Iterating the level-set bound yields
\[
 \mu(E_t)\le2^{-j}\frac{2R}{n^2}
             \le4\sqrt{2t}\,Rn^{-5/2},\qquad 0<t\le n/2.
\]
Since $e^{-g/4}=\int_g^\infty e^{-t/4}\,dt/4$, integration proves
the desired bound. The contribution $t>n/2$ is at most $e^{-n/8}$,
which is absorbed because $R\ge n$.

If $R\ge n^2/2$, use the Erd\H os bound \cite{erdos}
$2^{-n}\binom n{[n/2]}=O(n^{-1/2})$. To recall its argument,
replace the $w_i$ by their absolute values. Subsets producing a fixed
signed sum form an antichain, since adding a positive coefficient
strictly increases their sum. Counting permutations whose initial
segments contain a member of this antichain gives
$\sum_S\binom n{|S|}^{-1}\le1$, and hence its size is at most
$\binom n{[n/2]}$. This completes the proof in both cases.
\end{proof}

The repeated absolute values of the random coefficients can be controlled
by retaining a bounded number from each class. The tail of the number
retained is needed uniformly in the moment order.

\begin{prop}\label{moment}
Let $a,k,s$ be positive integers, let $T_1,\ldots,T_a$ be independent with law
$Bin(2s,1/2)-s$, and put
$\rho_1(T)=P_r(\sum_jr_jT_j=0)$ for independent uniform signs $r_j$.
There are absolute constants
$c_2,C_3$ such that
\[
 E(\rho_1(T)^k)\le\left(\frac{C_3}{as}\right)^{k/2}
\]
whenever $a\ge4k\ge4$ and $c_2a^{5/6}\le s\le a^2$.
\end{prop}
\begin{proof}
Take $c_2=10^6$, and write
\[
 \pi_0=P(T_j=0)\le(\pi s)^{-1/2}
        \le10^{-3}a^{-5/12},\qquad
 \pi_* =\max_{x\ge1}P(|T_j|=x)\le2(\pi s)^{-1/2}.
\]
Use the cap $\tau=\lceil20a\pi_*\rceil$, retaining each nonzero
entry unless $\tau$ previous retained entries have its absolute value.
Let $n$ be the number retained. For $n\ge1$, conditioning on the
other signs and applying Lemma \ref{halasz-pairs} gives
\[
 \rho_1(T)\le C_H\tau n^{-3/2},\qquad
 \tau\le\frac{24a}{\sqrt s}.
\]
The second estimate uses $s\le a^2$ to absorb the ceiling.

For $1\le d\le a/2$, choose $d$ locations containing all retained
entries. Along a history with at most $d$ retained entries, at most
$d/\tau$ absolute-value classes are full. A forced rejection therefore
has conditional probability at most $\pi_0+d/(20a)$. Iterating over
the remaining locations and taking a union bound gives
\[
 P(n\le d)\le\binom ad
                \left(\pi_0+\frac{d}{20a}\right)^{a-d}.
\]
Also $P(n=0)=\pi_0^a$, since the first nonzero entry would be retained.

Put $\beta=3k/2\le3a/8$ and
$B=(C_H\tau(a/2)^{-3/2})^k$. The contribution from $n\ge a/2$
is at most $B$. For $1\le d<a/2$, the contribution from $n=d$,
divided by $B$, is at most
\[
 \left(\frac ad\right)^\beta\binom ad
       \left(\pi_0+\frac{d}{20a}\right)^{a-d}.
\]
First suppose $d\ge20a\pi_0$, and put $u=d/a$. The logarithm of
this expression, divided by $a$, is at most
\[
 f(u)=u-(1-u)\log10+\left(\frac58-2u\right)\log u.
\]
On $0<u\le1/2$ we have
$f'(u)=\log10-1-2\log u+5/(8u)>0$ and
$f(1/2)<-3/8$. Summing these terms therefore gives at most
$ae^{-3a/8}<1$.

For $1\le d<20a\pi_0$, we have $d/a<1/16$ and
$\pi_0+d/(20a)<2\pi_0$. Summing the binomial coefficients bounds
the total contribution, divided by $B$, by
\[
 a^{3a/8}2^a(2\pi_0)^{15a/16}
 \le\left(2(0.002)^{15/16}a^{-1/64}\right)^a
 <(0.01)^a.
\]
Finally, since $C_H\tau\ge1$, the contribution from $n=0$, divided
by $B$, is at most
\[
 a^{3a/8}\pi_0^a\le(0.001)^a a^{-a/24}.
\]
All contributions sum to less than $3B$. The upper bound for $\tau$
now proves the proposition, for instance with
$C_3=9(24\cdot2^{3/2}C_H)^2$.
\end{proof}

\section{Induction on the height}

Define $E_k(L)$ by
$q_k(L)=L^{-k(k-1)/4}e^{E_k(L)}$. The preceding results give
\[
 E_{k+1}(L)\le\left(1-\frac1p\right)E_k(L)
       +\frac1pE_k(L_2)
       +\frac k2\log\frac{3C_3L}{L_1}
       +\frac{k(k-1)}{4p}\log\frac L{L_2},
\]
whenever the parameters of Proposition \ref{moment} are valid and
$as\ge L_1/3$. This follows by substituting Lemmas \ref{holder-split}
and \ref{holder-moment} and Proposition \ref{moment}, then collecting
the powers of $L$.

Fix $\gamma\ge1$, put $\alpha=1/(2\gamma)$, and choose
\[
 L_1=[\alpha L],\qquad L_2=L-L_1,\qquad
 a=\max\{4k,\lceil L_1^{1/3}\rceil\},\qquad
 p=[L_1/a],\qquad s=[p/2].
\]
The integer part for $L_1$ ensures $L_2\ge(1-\alpha)L$ and hence
$(L/L_2)^\gamma\le(1-\alpha)^{-\gamma}\le2$ exactly.
The chosen $a$ need not equal $[L_1/p]$, but Lemma \ref{holder-moment} applies to every $a$ with $ap\le L_1$. This is precisely what the choice of $p$ guarantees.

Let $k_0=\lceil(100c_2\gamma)^6\rceil$. For $k\ge k_0$ and
$L\ge9k^2$, all the moment hypotheses hold. Here are the details.
We have $L_1\ge\alpha L/2$. If $a=4k$, then
$p\ge L_1/(4k)-1$ and $s\ge L_1/(3a)$, so
\[
 s\ge\frac{3k}{16\gamma}\ge c_2(4k)^{5/6}.
\]
If $a>4k$, then $a\le2L_1^{1/3}$ and
$s\ge L_1/(3a)\ge a^2/24\ge c_2a^{5/6}$.
Both cases have $p\ge6$. Since $L_1\le a^3$, we also have
$s\le a^2$, and the same floor estimates give $as\ge L_1/3$.

Writing $x=L/k^2$, we further have
\[
 \frac{k^2}p\le\frac{5k}{\alpha x}+k.
\]
Indeed, when $a=4k$, the inequality
$\alpha L\ge20k+5$ gives $p\ge\alpha L/(5k)$.
When $a>4k$, we have $L_1>64k^3$, so $p\ge k$.
These observations also imply
\[
 \frac{k(k-1)}{4p}\log\frac L{L_2}
 \le\left(\frac{5}{2x}+\frac\alpha2\right)k<k.
\]
Thus all the parameter bounds are uniform in $\gamma$.

We can now finish the induction, keeping the constants absolute.

\begin{thm}\label{gram}
There are absolute constants $c,C$ such that, for every $\gamma\ge1$,
$k\ge1$ and $L\ge9k^2$, we have
\[
 q_k(L)\le L^{-\frac{k(k-1)}4}
 \exp\left(k^2\left[c+\frac{\log(2\gamma)}4
       +\frac{\log L}{4}\left(\frac{9k^2}L\right)^\gamma\right]
       +C\gamma^{12}\log L\right),
\]
with the supremum defining $q_k(L)$ taken over all Gram matrices.
\end{thm}
\begin{proof}
Fix $L_*$ and put
\[
 b=c+\frac14\log(2\gamma),\quad
 D=\frac{9^\gamma\log L_*}{4},\quad
 \varphi(x)=b+Dx^{-\gamma},\quad
 c=\frac14\log(6C_3)+1.
\]
Induct on $k$ to prove
\[
 E_k(L)\le k^2\varphi(L/k^2)+\frac{k_0^2}{4}\log L_*
\]
for every integer $1\le L\le L_*$. For $k\le k_0$, the extra
constant covers the trivial bound $E_k(L)\le k(k-1)\log L/4$.
For $L<9k^2$, the term $k^2D(L/k^2)^{-\gamma}$ covers it.

In the remaining step from $k$ to $k+1$, take
$L\ge9(k+1)^2$ and the parameters above. Substitution in the
recursion bounds its right side by
\[
 k^2\varphi(x)+\left(\frac{5k}{\alpha x}+k\right)Dx^{-\gamma}
 +k\left(\frac12\log(6C_3)+\frac12\log(2\gamma)+1\right)
 +\frac{k_0^2}{4}\log L_*.
\]
Here $(L/L_2)^\gamma-1\le1$, and
$L/L_1\le2/\alpha$. On the other hand, convexity gives
\[
 (k+1)^2\varphi(L/(k+1)^2)
 \ge k^2\varphi(x)+2kb+(2+2\gamma)kDx^{-\gamma}.
\]
Since $5/(\alpha x)+1=10\gamma/x+1\le2+2\gamma$ for $x\ge9$,
and $2b$ exceeds the other coefficient of $k$, the induction closes.
Set $L_*=L$ and absorb $k_0^2/4$ into $C\gamma^{12}$.
\end{proof}

For $L\ge18k^2$, take
$\gamma=\lceil2\log\log L/\log2\rceil$. For large $L$, the theorem
then gives the useful explicit form
\[
 E_k(L)\le\frac{k^2}{4}\log\log\log L+O(k^2)
                 +O\bigl((\log\log L)^{12}\log L\bigr).
\]
All constants in this display are absolute. In particular, the error is $o(L)$ when $L$ is of order
$k^2\log\log k$. At a sufficiently large constant multiple of
$k^2\log\log\log L$, the error is a sufficiently small fixed multiple
of $L$, which will be enough for the exceptional-set estimate.

For the explicit choice $c_2=10^6$, the induction starts at
$k_0=\lceil10^{48}\gamma^6\rceil$. Thus its additive constant is of
order $10^{96}\gamma^{12}\log L$. This is harmless for the asymptotic
result, since $(\log\log L)^{12}\log L=o(L)$, but it gives no useful
numerical threshold. The constants have not been optimized.

\section{Exceptional orthogonal matrices}

An exceptional event under the independent-column law must be compared
with the probability of orthogonality. We retain that constraint by
splitting the columns. For a uniform $M\times N$ sign matrix, let
$\mathcal O_{M,N}$ denote row orthogonality, so
\[
 P(\mathcal O_{M,N})=2^{-MN}|B_M(N,2)|.
\]
Specifying the row Gram of a matrix of width $L$ is equivalent to
specifying its off-diagonal sum
\[
 S_L=\sum_{a=1}^L(v_iv_j)_{i<j},
\]
since the diagonal is always $L$. The largest probability of such a
sum is therefore $q_M(L)$.

\begin{lem}\label{split-basic}
Let $N=2L$, and let $f:\{-1,1\}^M\to[0,1]$ have mean $\rho>0$.
For the event
\[
 \mathcal E_f=\left\{\sum_{a=1}^N f(v_a)\le\frac{\rho N}{2}\right\},
\]
we have
\[
 P(\mathcal E_f\cap\mathcal O_{M,N})
 \le 2e^{-\rho N/16}q_M(L)
\]
for every even $N$.
\end{lem}

\begin{proof}
Divide the columns into $2$ independent halves $A,B$. The event
$\mathcal E_f$ implies that at least one half has its sum of $f$ at most
$\rho L/2$. For such a half, the elementary lower-tail estimate is
\[
 P\left(\sum_{a=1}^L f(v_a)\le\frac{\rho L}{2}\right)
 \le e^{-\rho L/8}.
\]
Indeed, $e^{-x/2}\le1-x/2+x^2/8\le1-3x/8$ on $[0,1]$.
Markov's inequality and independence give the displayed bound.

Condition on all columns of $A$. Orthogonality of the full matrix requires
$S_B=-S_A$, which has conditional probability at most $q_M(L)$.
Thus the contribution where $A$ is the exceptional half is at most
$e^{-\rho L/8}q_M(L)$. Interchange $A,B$ and add. No independence between
$\mathcal E_f$ and $S_A$ has been assumed.
\end{proof}

Let $\mathcal B_{M,N}$ be the event that at least one prefix through
height $M$ fails Definition \ref{good}. A test on a prefix is treated
as a function of the full column, ignoring the other entries.
Lemmas \ref{tests} and \ref{split-basic} give
\[
 P(\mathcal B_{M,N}\cap\mathcal O_{M,N})
 \le2K_Me^{-N/2048}q_M(N/2).
\]
This estimate is unconditional. No claim about exponential rarity in
every prescribed Gram fibre is needed.

The normalization by $F_{M,N}$ gives the following consequence.

\begin{prop}\label{exceptional}
There are absolute constants $C_*,c>0$ such that
\[
 2^{kN}P(\mathcal B_{k,N}\cap\mathcal O_{k,N})
       \le e^{-cN}F_{k,N}
\]
uniformly for $1\le k\le M$, as $N\to\infty$, with $4\mid N$ and
$N\ge C_*M^2\log\log\log N$.
\end{prop}
\begin{proof}
For $k=1$ the first row always passes the tests: each summand is
$1-\cos(2\theta)$, independently of its sign, and on $\mathcal D_A$
this is at least $1/2$. Thus the failure probability is zero.
For $k\ge2$, put $d=\binom k2$. By the definition of $E_k$,
\[
 q_k(N/2)=(N/2)^{-d/2}e^{E_k(N/2)}.
\]
Divide the splitting bound by
$2^{-kN}F_{k,N}=2^{(k-1)^2}(2\pi N)^{-d/2}
e^{-k(k-1)(2k-1)/(24N)}$ to get
\[
 \frac{2^{kN}P(\mathcal B_{k,N}\cap\mathcal O_{k,N})}{F_{k,N}}
 \le \exp\left(-\frac N{2048}+E_k(N/2)
                                      +O(k^2+k^3/N)\right).
\]
Here $\log(2K_k)=O(k\log(2k))$ is absorbed in $O(k^2)$.
In Theorem \ref{gram}, take
\[
 \gamma=\lceil2\log\log(N/2)/\log2\rceil.
\]
We obtain, uniformly for $k\le M$,
\[
 E_k(N/2)\le\frac{k^2}4\log\log\log N+O(k^2)
                         +O((\log\log N)^{12}\log N).
\]
Its width hypothesis holds eventually because $N/M^2\to\infty$.
Dividing the leading error by $N$ gives at most $1/(4C_*)$.
The other errors are $o(N)$ uniformly, including the term involving
only logarithms. Choose $C_*$ sufficiently large and then let $N$
exceed an absolute threshold. The negative exponential remains.
\end{proof}

The denominator in this argument is explicit. In particular, the
proposition does not presuppose a lower bound for $|B_k(N,2)|$.
This allows the same estimate to control the first failure of a
sequential construction.

\section{Sequential counting and the asymptotic formula}

Start with the all-$1$ row, and choose each new row uniformly among the
available orthogonal sign extensions. Stop when a prefix first fails
Definition \ref{good}. In the range of Proposition \ref{exceptional}, all good prefixes satisfy Proposition \ref{subgaussian} for sufficiently large $N$. Let $\mathcal Q$ denote this stopped probability law.

For a $4$-element row set $S$, define $\widetilde C_S=C_S$ if the process
reaches row $\max S$ from a good preceding prefix, and define it to be
zero otherwise. This includes the case where the newly reached prefix
is itself the first bad one.

\begin{lem}\label{correlation}
With $\beta=1/100$, we have
\[
 E_{\mathcal Q}\left(e^{\beta\widetilde C_S^2/N}\right)\le2.2
\]
for every $4$-element set $S$ of row indices available in the process.
\end{lem}

\begin{proof}
Condition immediately before the row $r=\max S$ is sampled. On paths
which have already stopped the variable is zero. Otherwise the vector
\[
 w_j=\frac1{\sqrt N}\prod_{i\in S-\{r\}}H_{ij}
\]
is a unit vector determined by the preceding rows, and
$C_S/\sqrt N=x\cdot w$. Proposition \ref{subgaussian} gives the
conditional bound. Taking expectations proves the result.
\end{proof}

The correlation contribution accumulated up to height $M$ is
\[
 L(H)=\frac2{N^4}\sum_{k<M}S_4(H_{[k]})
     =\frac2{N^4}\sum_{\substack{S\subset\{1,\ldots,M-1\}\\|S|=4}}
                 (M-\max S)C_S(H)^2.
\]
Here $H_{[k]}$ denotes the first $k$ rows. Write $\widetilde L$ for the
same expression with stopped correlations.

\begin{prop}\label{average}
Put $A_{M,N}=2\binom M5/N^3$. If $A_{M,N}\le\beta=1/100$, then
\[
 1\le E_{\mathcal Q}(e^{\widetilde L})
 \le1+\frac{1.2}{\beta}A_{M,N}
 =1+O\left(\frac{M^5}{N^3}\right),
\]
without any independence assumption on the fourth correlations.
\end{prop}

\begin{proof}
Write $Y_S=\widetilde C_S^2/N$ and $a_S=2(M-\max S)/N^3$. Then
\[
 \sum_Sa_S=\frac2{N^3}\sum_{k<M}\binom k4=A_{M,N}.
\]
If this is zero there is nothing to prove. Otherwise convexity gives
\[
 e^{\sum_Sa_SY_S}\le
 \sum_S\frac{a_S}{A_{M,N}}e^{A_{M,N}Y_S}.
\]
Since $Y_S\ge0$ and $A_{M,N}\le\beta$, we also have
\[
 e^{A_{M,N}Y_S}\le
 1+\frac{A_{M,N}}\beta(e^{\beta Y_S}-1).
\]
Take expectations and apply Lemma \ref{correlation}. The lower bound
follows from $\widetilde L\ge0$.
\end{proof}

If $\mathcal A$ is the event that all prefixes through height $M$ are
good and $p_{M,N}=P_{\mathcal Q}(\mathcal A^c)$, this also gives
\[
 1-p_{M,N}\le E_{\mathcal Q}(1_{\mathcal A}e^{L(H)})
 \le1+O\left(\frac{M^5}{N^3}\right).
\]
This is the weighted estimate needed to count good paths.

We now make the conversion from sequential probability to a matrix
count explicit. A normalized matrix whose prefixes are all good has
probability
\[
 \mathcal Q(H)=\prod_{k<M}\frac1{R(H_{[k]})}.
\]
Consequently, if $\mathcal A$ denotes the good-path event, its number
of normalized terminal matrices is exactly
\[
 \left(\prod_{k<M}V_k\right)
 E_{\mathcal Q}\left(1_{\mathcal A}
             \prod_{k<M}\frac{R(H_{[k]})}{V_k}\right).
\]
This identity is needed because the sequential law is generally not
uniform on all terminal matrices.

Combining Proposition \ref{secondcentral} and Lemma \ref{tail} gives,
on good matrices in the regimes considered below,
\[
 \log\frac{R(H)}{V_k}
 =-\frac{k(k-1)(k-2)}{12N^2}+\frac{2S_4(H)}{N^4}+r_k(H).
\]
The errors on a good path satisfy
\[
 \sum_{k<M}|r_k(H_{[k]})|
 \le C\frac{M^{11/2}}{N^3}
   +CM e^{CM-cN/M}+CM e^{CM\log N-cN},
\]
for positive constants depending only on the decay condition. We used
$\sum_{k<M}k^{9/2}=O(M^{11/2})$ and the Gaussian and outer tails.
Also,
\[
 \sum_{k<M}\frac{k(k-1)(k-2)}{12N^2}
 =\frac{\binom M4}{2N^2}=D_{M,N}.
\]

We can now prove the full count in the new range.

\begin{thm}\label{refinement}
There is an absolute constant $C_*>0$ such that
\[
 \log\frac{|B_M(N,2)|}{F_{M,N}}
 =-\frac{\binom M4}{2N^2}
       +O\left(\frac{M^{11/2}}{N^3}\right)
\]
uniformly as $N\to\infty$, for integers $M\ge1$, $4\mid N$ and
$N\ge C_*M^2\log\log\log N$.
\end{thm}
\begin{proof}
The case $M=1$ is exact. Suppose $M\ge2$, and use the stopped process
above. A specified normalized matrix whose first failure is at height
$k$ has sequential probability
\[
 \prod_{j<k}\frac1{R(H_{[j]})}
 =(1+o(1))\left(\prod_{j<k}V_j\right)^{-1},
\]
uniformly in $k\le M$, by Proposition \ref{firstorder}. The number of
such matrices is at most
$2^{(k-1)N}P(\mathcal B_{k,N}\cap\mathcal O_{k,N})$. Indeed, column
normalization has $2^N$ preimages and preserves both the tests and
orthogonality. Since $F_{k,N}=2^N\prod_{j<k}V_j$, Proposition
\ref{exceptional} bounds the sequential probability of a first failure
at height $k$ by $(1+o(1))e^{-cN}$. Summing over $k\le M$ gives
\[
 p_{M,N}=P_{\mathcal Q}(\mathcal A^c)\le e^{-c'N}
\]
for some absolute $c'>0$. A good prefix always has an extension by
Proposition \ref{subgaussian}, so there is no other stopping event.

The polynomial part of the accumulated local error is
$O(M^{11/2}/N^3)$. The exponential terms displayed above are absorbed
in that bound. To see the required uniformity, put $f=N/M^2$.
Here $f\to\infty$, $M\log N=o(N)$, and
$N/M=Mf$ dominates both $M$ and $\log N$. Thus the negative terms in
the exponential remainders dominate their positive terms and every
fixed power of $N$. Also $M^5/N^3\to0$, so Proposition \ref{average}
applies for sufficiently large $N$.

The exact path-counting identity and the stopped correlation estimate
therefore give the number of normalized good matrices as
\[
 \left(\prod_{k<M}V_k\right)e^{-\binom M4/(2N^2)}
 \left(1+O\left(\frac{M^{11/2}}{N^3}\right)\right).
\]
Restore the $2^N$ choices of first row. Proposition \ref{exceptional}
at height $M$ bounds all the remaining orthogonal matrices by
$e^{-cN}F_{M,N}$. Since $\binom M4/(2N^2)=o(1)$ and the polynomial
remainder tends to zero, taking a logarithm proves the theorem.
\end{proof}

Both the lower and upper estimates have now been obtained from the
same exceptional-set bound. A small failure probability under the
sequential law is used only for the good-path count; the exceptional
matrix count is bounded separately under the uniform sign law.

\section{Lower bounds at the quadratic scale}

Blackthorn's sequential construction gives lower bounds at widths not
covered by Theorem \ref{refinement}. Its good sets depend on a target
height $T$ and are defined by conditions (I1) and (I2) in his Appendix B
\cite{blackthorn}. Condition (I2) is Definition \ref{decay} with
$c_0=10^{-3}$. For $T\le c_*N/\log N$, his Lemma B.1 gives positive
extension counts and the exponential-moment estimate used in
Lemma \ref{correlation}.

Let $\mathcal Q$ now denote the sequential law stopped at the first
failure of these conditions, and let $\tau$ be that first height, with
$\tau=T+1$ if all prefixes through $T$ are good. His Lemma B.2 states
survival with probability at least $1/2$. Its proof gives the following
stronger estimate when its error terms are retained.

\begin{prop}[Extracted from Blackthorn \cite{blackthorn}]\label{survival}
There is an absolute $c_*>0$ such that
\[
 P_{\mathcal Q}(\tau\le T)\le e^{-T}+O(N^{-100})
\]
for sufficiently large $N$, uniformly for $4\mid N$ and integer
$1\le T\le c_*N/\log N$.
\end{prop}
\begin{proof}
The case $T=1$ has no failure. For $T\ge2$, the potential
supermartingale in his proof bounds failure of (I1) by
$e^{-\max(T,10)}\le e^{-T}$. At height $k\ge2$, each net point for
(I2) has failure probability at most $(k+1)3^kN^{-100k}$, and the
number of net points, including all shells and the outer net, is at
most $O(\log N)N^{2k}$. Thus their total contribution is at most
\[
 O(\log N)\sum_{k=2}^T(k+1)(3N^{-98})^k
 =O((\log N)N^{-196})=O(N^{-100}).
\]
These are the estimates in the proof of his Lemma B.2, before rounding
its final failure bound to a constant.
\end{proof}

Applying this construction with target height $M$ gives an asymptotic
count for a subset at the quadratic scale. Put
$D_{M,N}=\binom M4/(2N^2)$, as above.

\begin{thm}\label{quadratic}
There is an absolute $C_*>0$ such that the matrices whose normalized
prefixes are good in Blackthorn's sense, with target height $M$, form
subsets $\mathcal G_{M,N}\subset B_M(N,2)$ with
\[
 |\mathcal G_{M,N}|=(1+o(1))F_{M,N}e^{-D_{M,N}}
\]
whenever $M\to\infty$, $4\mid N$ and $N\ge C_*M^2$.
\end{thm}
\begin{proof}
For large $M$, the target height lies within Blackthorn's permitted
range, and Proposition \ref{survival} gives
$p_{M,N}\le e^{-M}+O(N^{-100})$. His Lemma B.1 gives the input for
Lemma \ref{correlation}, so Proposition \ref{average} applies to this
stopped law as well.

Choose $C_*$ large enough to cover the local estimates with $c_0=10^{-3}$.
The accumulated polynomial error is
$O(M^{11/2}/N^3)=O(M^{-1/2})$, and $M^5/N^3=O(M^{-1})$.
Increasing $C_*$ if necessary also makes
$M e^{CM-cN/M}\to0$. The outer error
$M e^{CM\log N-cN}$ tends to zero uniformly in the stated range.
The path-counting identity used in Theorem \ref{refinement} and
\[
 1-p_{M,N}\le E_{\mathcal Q}(1_{\mathcal A}e^{L(H)})
                 \le1+O(M^5/N^3)
\]
now give the assertion after restoring the $2^N$ choices of first row.
\end{proof}

The subset count supplies a full-count lower bound throughout the
superquadratic regime, including the range below Theorem \ref{refinement}.

\begin{cor}\label{lower}
We have
\[
 |B_M(N,2)|\ge(1-o(1))F_{M,N}
\]
as $N\to\infty$, with $4\mid N$ and $N/M^2\to\infty$.
\end{cor}
\begin{proof}
Use Blackthorn's good sets with target
$T=\max\{M,[\log N]+1\}$. Then $T^2/N\to0$ and
$T\le c_*N/\log N$ eventually. Proposition \ref{survival} shows that
all prefixes through $M$ are good with probability $1-o(1)$.
Proposition \ref{firstorder}, with $c_0=10^{-3}$, gives uniformly on
such paths
\[
 \sum_{k<M}\left|\frac{R(H_{[k]})}{V_k}-1\right|=o(1).
\]
Thus each normalized good terminal matrix has sequential probability
$(1+o(1))(\prod_{k<M}V_k)^{-1}$. Summing these probabilities and
restoring the first row gives a subset of size $(1+o(1))F_{M,N}$.
This argument also covers bounded $M$.
\end{proof}

If $N/M^2\to\alpha>C_*$, Theorem \ref{quadratic} yields
\[
 |B_M(N,2)|\ge(1-o(1))F_{M,N}e^{-1/(48\alpha^2)}.
\]
The unresolved issue at this scale is the matching upper bound, since
survival under the sequential law does not count all exceptional matrices.

\section{Exact checks and the quadratic boundary}

We record checks of the local coefficient and the scalar moments. The uniform estimates in
the preceding sections are the proof of the counting statements; the
checks below provide independent information about the coefficient.

For height $4$, normalizing the first row leaves $8$ column types.
The orthogonality equations force their multiplicities to be $a$ on
one parity class and $b$ on the other, with $a+b=N/4$. Hence
\[
 |B_4(N,2)|=2^N N!\sum_{a+b=N/4}\frac1{a!^4b!^4}.
\]
Evaluation of this exact finite sum gives the following values.
\begin{center}
\begin{tabular}{r r}
\toprule
$N$ & $N^2\log(|B_4(N,2)|/F_{4,N})$\\
\midrule
160 & $-0.480425884822840573$\\
320 & $-0.490288814737437185$\\
640 & $-0.495163359147860480$\\
1280 & $-0.497586414095248621$\\
\bottomrule
\end{tabular}
\end{center}
The predicted limit is $-1/2$. The script \texttt{heightfour.py} in \texttt{code041} forms the
count as an exact integer and evaluates the logarithm with $80$-digit
decimal arithmetic. Its saved output reproduces this table.

A second check uses the pair-product Fourier variables of de Launey--Levin
and Davis. Let $z_e$ be independent standard Gaussian variables on the
edges of the complete graph on $M$ vertices, and let $T$ be the sum of
its triangle monomials. Write
\[
 d=\binom M2,\qquad t=\binom M3,\qquad b=\binom M4.
\]
The first coefficient of the formal integral expansion is
$a_1=-d/4-t/2$. To identify the next coefficient, write
$A_r=i^r\kappa_r/r!$, where $\kappa_r$ is the $r$th cumulant of
$\sum_{i<j}z_{ij}\epsilon_i\epsilon_j$ in independent signs
$\epsilon_i$, with the $z_{ij}$ held fixed. Expectations below are in
the Gaussian edge variables.

The terms at order $N^{-2}$ arise from
\[
 E(A_6),\quad E(A_3A_5),\quad \frac12E(A_4^2),\quad
 \frac12E(A_3^2A_4),\quad \frac1{24}E(A_3^4).
\]
Wick contraction gives their respective values as follows.
\begin{center}
\begin{tabular}{c c}
\toprule
Contribution & Value\\[2pt]
\midrule
$E(A_6)$ & $-\frac d3+\frac t2$\\[5pt]
$E(A_3A_5)$ & $-3t$\\[5pt]
$\frac12E(A_4^2)$ & $\frac{3b}{2}+\frac{d^2}{32}+\frac d3$\\[5pt]
$\frac12E(A_3^2A_4)$ & $-6b+\frac{td}{8}+\frac{3t}{2}$\\[5pt]
$\frac1{24}E(A_3^4)$ & $4b+\frac{t^2}{8}+t$\\[2pt]
\bottomrule
\end{tabular}
\end{center}
Their sum is $a_1^2/2-b/2$. Taking the logarithm leaves $-b/2$, which
agrees with the coefficient in Theorem \ref{refinement}.

The last row of the table uses the identity
\[
 E(T^4)=3t^2+24t+96b.
\]
The contributing configurations are $4$ identical triangles, $2$
pairs of triangles, and the $4$ distinct triangular faces of a
tetrahedron. The first type contributes $27t$. The second contributes
$3t(t-1)+72b$, distinguishing pairs sharing an edge. The tetrahedra
contribute $24b$. This proves the identity.

For $M=2$, the exact count is $2^N\binom N{N/2}$. Stirling's
expansion gives
\[
 \log\frac{|B_2(N,2)|}{F_{2,N}}
 =\frac1{24N^3}+O(N^{-5}),
\]
consistent with the vanishing second coefficient at this height.

At height $3$, the $4$ normalized column multiplicities are all $N/4$.
Indeed, their sum is $N$, and the $3$ row inner products are the other
$3$ Fourier coefficients on the group $\mathbb Z_2^2$. Orthogonality
sets these coefficients to zero. Consequently
\[
 |B_3(N,2)|=\frac{2^N N!}{(N/4)!^4},\qquad
 \log\frac{|B_3(N,2)|}{F_{3,N}}=\frac{17}{24N^3}+O(N^{-5}).
\]
The second identity follows by retaining the term $-1/(360N^3)$
in Stirling's expansion of $\log N!$. In the ratio above its
coefficient is $(4\cdot4^3-1)/360=17/24$.
Thus heights $2$ and $3$ both have zero coefficient at order $N^{-2}$,
and height $4$ is the first case with the correction in
Theorem \ref{refinement}. These formulas also give exact independent
checks of the orthogonal Gram probabilities at small heights.

The script \texttt{exact\_moments.py} evaluates the scalar moments
with rational arithmetic at small heights. For $k=1$, we have
\[
 E(\rho_1(T))=4^{-as}\binom{2as}{as}.
\]
For $k=2$, conditioning on the $2$ normalized column types gives
\[
 E(\rho_1(T)^2)=\frac1{2^a4^{as}}
 \sum_{j=0}^a\binom aj\binom{2sj}{sj}\binom{2s(a-j)}{s(a-j)}.
\]
For $k=3$, the $4$ normalized column types form the matrix
\[
 \begin{pmatrix}
 1&1&1&1\\
 1&1&-1&-1\\
 1&-1&1&-1
 \end{pmatrix}.
\]
Its kernel is generated by $(1,-1,-1,1)^t$. Conditioning on the
column multiplicities gives
\[
 E(\rho_1(T)^3)=\frac1{4^{(s+1)a}}
 \sum_{n_1+\cdots+n_4=a}\frac{a!}{\prod_i n_i!}
 \sum_{|t|\le s\min_i n_i}\prod_{i=1}^4\binom{2sn_i}{sn_i+t}.
\]
Indeed, within a column class the sum of the independent $T_j$ has
law $Bin(2sn_i,1/2)-sn_i$. The zero vector equation
forces these $4$ sums to be the coordinates of the kernel vector
times one integer $t$. Symmetry removes its signs from the formula.

Some values of the scaled moment $(as)^{k/2}E(\rho_1(T)^k)$ are
shown below. The saved output contains exact numerators and
denominators for all $14$ cases computed by the script.
\begin{center}
\begin{tabular}{r r r r}
\toprule
$k$ & $a$ & $s$ & Scaled moment\\
\midrule
1 & 8 & 64 & $0.564051858785$\\
2 & 8 & 64 & $0.781588760352$\\
2 & 16 & 64 & $0.660392231805$\\
3 & 12 & 16 & $0.848422036323$\\
3 & 24 & 16 & $0.767841621538$\\
\bottomrule
\end{tabular}
\end{center}
These are finite evaluations of the quantity being bounded. They do
not determine the best uniform constant in Proposition \ref{moment}.

The script \texttt{gram\_fibres.py} also enumerates the largest Gram
probabilities at small heights. It normalizes the first entry of each
column to $1$, enumerates all column multiplicities, and weights them
by exact multinomial coefficients. For multiplicities $(n_v)$, the
weight is $L!/\prod_vn_v!$, and summing all weights gives
$2^{(k-1)L}$. The script checks this identity before comparing the
fibres. Its finite examples are as follows.
\begin{center}
\begin{tabular}{r r r c}
\toprule
$k$ & $L$ & Multiplicity patterns & Maximum at $L1_k$\\
\midrule
3 & 12 & 455 & yes\\
4 & 4 & 330 & yes\\
4 & 8 & 6435 & yes\\
4 & 12 & 50388 & yes\\
4 & 16 & 245157 & yes\\
4 & 20 & 888030 & yes\\
5 & 8 & 490314 & yes\\
\bottomrule
\end{tabular}
\end{center}
The saved output retains the exact numerator and denominator of each
maximum, together with a maximizing Gram. Theorem \ref{gram} makes
no maximum-at-zero assumption. All $3$ scripts use only Python's
standard library.

We finish with the limit of the present argument. If $L/k^2$ is fixed
and larger than $9$, making
$\log L\,(9k^2/L)^\gamma$ bounded requires $\gamma$ to grow. The
term $\frac14\log(2\gamma)$ then grows as well. Thus the bound in
Theorem \ref{gram} does not give a loss of order $O(k^2)$ at fixed
quadratic width.

The difficulty cannot be removed by imposing a uniform extension
estimate on every partial matrix. If a square Hadamard matrix of
order $k$ has each column repeated $r=N/k$ times, with $r$ even, then
\[
 R(H)=\binom r{r/2}^k,\qquad
 \frac{R(H)}{V_k}=(1+o(1))\,2\left(\frac k4\right)^{k/2}
\]
when $N/k^2\to\infty$. The first identity follows by summing the
new row separately on the repeated-column groups; the second follows
from Stirling's formula. These exceptional extension counts can be
large even where the full counting asymptotic holds.

\begin{question}
For sufficiently large fixed $\alpha$, do we have
\[
 |B_M(N,2)|\le(1+o(1))F_{M,N}e^{-\binom M4/(2N^2)}
\]
as $M\to\infty$, with $4\mid N$ and $N/M^2\to\alpha$?
\end{question}

The matching lower bound follows from Theorem \ref{quadratic}.
An affirmative answer would therefore give the full counting asymptotic
at that fixed quadratic width.

\phantomsection
\end{document}